\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Generic nonreducedness for commuting triples}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\tr}{\operatorname{tr}}
\title{Generic nonreducedness for commuting triples}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For triples of commuting complex matrices of any fixed size, the principal
component is the only component at whose generic point the commuting
scheme is reduced. In particular the entries of the three pairwise
commutators generate a nonradical ideal in every size at least 29.
We also deduce that the smoothable component of the Hilbert scheme of
points in affine three-space is its only generically reduced component.
The proof uses a linear system over a polynomial ring in one variable.
If a component is generically reduced, two actions on a kernel and a
cokernel give an upper bound on the dimension of the space of constant
terms of solutions. Unless the generic triple belongs to the principal
component, this bound falls short of an elementary lower bound by at
least one.
\end{abstract}

\section{The commuting scheme}

Let $R_N$ be the polynomial ring over $\C$ on the entries of three
$N$-by-$N$ matrices $T_1,T_2,T_3$. Write $[A,B]=AB-BA$. Let $I_N$
be the ideal generated by all entries of $[T_i,T_j]$ for $i<j$, and put
$\mathcal C_N=\operatorname{Spec}(R_N/I_N)$. The \emph{principal
component} is the closure of the simultaneously diagonalizable triples.
Throughout, generic reducedness along a component means reducedness of
the local ring of the full scheme at the generic point of that component.

\begin{theorem}\label{thm:main}
For every $N\ge1$, the principal component is generically smooth in
$\mathcal C_N$. Every other irreducible component of $\mathcal C_N$
is generically nonreduced.
\end{theorem}

\begin{corollary}\label{cor:large}
For every $N\ge29$, $I_N\ne\sqrt{I_N}$.
\end{corollary}

Chen and Ng\^o discuss the reducedness question for commuting schemes
in \cite[Section~3]{CN}. Jelisiejew and \v{S}ivic established generic
nonreducedness examples for four or more matrices
\cite[Theorem B]{JS}. For triples, the reducibility range used in
Corollary~\ref{cor:large} is known from the dimension argument of
Holbrook and Omladi\v{c} \cite{HO} with the observation of
Ngo and \v{S}ivic \cite[p.~238]{NS}. See also \cite[Section~1]{JS}.
We give a direct dimension count in Section~\ref{sec:large}.
We make no claim that 29 is the smallest size giving a nonradical
ideal. Even on an irreducible underlying space, generic reducedness
leaves open the possibility of embedded nilpotents.

Our use of a matrix presentation and the two actions at its ends is
inspired by Lin's work on the algebra generated by three commuting
matrices \cite[Sections~2, 4--5]{Lin}. We use the presentation $tI-X$
and count constant coefficients of solutions to a linear system.
The argument is independent of the dimension bound for the generated
algebra.

\section{The principal component and the generic point}

The open set where $T_1$ has distinct eigenvalues is smooth and
irreducible of dimension $N^2+2N$. In fact over the corresponding
open set of first matrices the other two matrices are arbitrary
polynomials in $T_1$ of degree less than $N$. This description holds
scheme-theoretically. Locally one may take a fixed vector $u$ for
which $u,T_1u,\ldots,T_1^{N-1}u$ form a basis. The coefficients of a
commuting matrix in the power basis are read off from its value on
$u$, and equality on that vector gives equality on the whole basis.
The two resulting polynomials commute automatically. These opens cover
the distinct-eigenvalue locus. Its closure is the principal component,
since one can vary the first diagonal entries in a simultaneous
diagonalization to make them distinct. This proves the assertion on
the principal component.

We will also use the following elementary observation over any
algebraically closed extension $K$ of $\C$.

\begin{lemma}\label{lem:pair}
If $A,B$ commute and $C\in K[A,B]$, the triple $(A,B,C)$ belongs
to the closure of the simultaneously diagonalizable triples.
\end{lemma}
\begin{proof}
Write $C=f(A,B)$. There is a cyclic matrix $H$ commuting with $A$.
In a Jordan basis for $A$, use one Jordan block on each block of $A$,
giving these blocks pairwise distinct eigenvalues. Then $B+sH$ is
cyclic for general $s$, as seen from the leading coefficient of the
cyclic-basis determinant using a cyclic vector of $H$. For such $s$,
$A$ is a polynomial $g$ in $B+sH$, since it commutes with this
cyclic matrix. The triple
\[
 \big(A,B+sH,f(A,B+sH)\big)
\]
is in the stated closure by varying the single matrix $D=B+sH$
in $(g(D),D,f(g(D),D))$ to matrices with distinct eigenvalues.
Specialization to $s=0$ proves the claim.
\end{proof}

Fix a minimal prime $\mathfrak p$ of $I_N$ for which
$\mathcal C_N$ is reduced at $\mathfrak p$. Let
$F=\operatorname{Frac}(R_N/\mathfrak p)$ and let $K$ be an algebraic
closure of $F$. Write $\mathbf T$ for the generic triple in $\Mat_N(K)$.
Each triple $\mathbf U$ satisfying
\[
 [U_i,T_j]+[T_i,U_j]=0\qquad(i<j)
\]
has the form $\mathbf U=D\mathbf T$ for a $\C$-derivation $D:K\to K$
acting entrywise. Indeed prescribing the derivatives of the variables
defines a derivation $R_N\to K$ relative to evaluation at $\mathbf T$.
It kills $I_N$ by these equations. The local ring at a minimal prime,
if reduced, is a field. Thus for $f\in\mathfrak p$ there is
$h\notin\mathfrak p$ with $hf\in I_N$, so the derivation kills $f$.
It descends to $R_N/\mathfrak p$, extends to $F$ by the quotient
rule and then to $K$ by separability. For the last step, differentiating
the separable minimal polynomial gives the unique extension to each
simple algebraic extension.

Decompose $\mathbf T$ into simultaneous generalized eigenspaces by
decomposing successively for the three operators. Choose any block,
of size $n$. Subtract its three scalar eigenvalues and conjugate
within the block, obtaining commuting nilpotents $X,Y,Z$ with $X$ in
standard Jordan form. Call a triple $(x,v,w)$ a tangent vector at this
point if
\[
 [x,Y]+[X,v]=[x,Z]+[X,w]=[v,Z]+[Y,w]=0 .
\]
Every such triple is of the form
\begin{equation}\label{eq:der}
 \begin{aligned}
 x&=\alpha I+[S,X],\\
 v&=\beta I+DY+[S,Y],\\
 w&=\gamma I+DZ+[S,Z]
 \end{aligned}
\end{equation}
for a matrix $S\in\Mat_n(K)$, three scalars and a $\C$-derivation
$D$ of $K$. To see this, extend the tangent vector by zero on the
other blocks, conjugate back, and use the generic point property just
proved. If $G$ is the full basis change and $T_i=GJ_iG^{-1}$, then
\[
 G^{-1}D(T_i)G=DJ_i+[G^{-1}DG,J_i].
\]
Take the chosen diagonal block, using block diagonality of $J_i$.
The three eigenvalue derivatives give the scalars, and $DX=0$.

\section{Two end actions}

Set $V=K^n$, $V_+=V/XV$, $V_-=\ker X$, and
$r=\dim V_+=\dim V_-$. Both $Y$ and $Z$ act on the two end spaces.

\begin{lemma}\label{lem:end}
Let $A,B$ be commuting nilpotents of size $r$ over $K$, and let $s$
be the number of Jordan blocks of $A$. The space of pairs
\[
 (DA+[L,A],\, DB+[L,B])
\]
as $D$ ranges over $\C$-derivations of $K$ and $L$ over $\Mat_r(K)$
has dimension at most $r^2-s$.
\end{lemma}
\begin{proof}
The space changes by conjugation under a basis change over $K$,
since differentiating the basis change adds a simultaneous commutator.
Put $A$ in standard Jordan form, so $DA=0$. Write $E$ for the
centralizer of $A$ and $e=\dim E$. The first component has image of
dimension $r^2-e$. In the kernel of the first projection, $L\in E$
and the second component lies in $E$.

For each block length $j$ of multiplicity $m_j$, set
\[
 W_j=\ker A^j\big/\big(\ker A^{j-1}+A\ker A^{j+1}\big).
\]
Inspecting one Jordan block gives $\dim W_j=m_j$. The action map
$E\to\prod_j\End(W_j)$ is surjective. Arbitrary matrices mixing
blocks of a fixed length in the same way along each chain give
independent actions. The projections use constant coefficients in the
Jordan bases. If $B_j$ denotes the induced nilpotent on $W_j$, the
projected second component is $DB_j+[L_j,B_j]$. Differentiating a
Jordan presentation of $B_j$ shows that $DB_j$ is itself a commutator
with $B_j$. The commutator space has codimension at least $m_j$,
since the centralizer contains the independent powers on each separate
Jordan block, extended by zero on all others. Thus the second component
in this kernel has dimension at most $e-\sum_jm_j=e-s$.
Adding the two bounds proves the lemma.
\end{proof}

If $Y$ has just one Jordan block on $V_+$, a cyclic vector there
lifts to a generator of $V$ over $K[X,Y]$. Indeed the quotient by
the submodule it generates equals its image under the nilpotent $X$,
so vanishes. In this case $Z\in K[X,Y]$, since it agrees on a
generator with some polynomial in $X,Y$ and commutes with both.
The same conclusion holds if $Y$ has one Jordan block on $V_-$.
Apply the argument to the dual, using
$V^\vee/X^{\mathsf T}V^\vee=(\ker X)^\vee$ by restriction,
and transpose back. We show next that one of these cases always occurs
under~\eqref{eq:der}.

\section{Polynomial perturbations}

Suppose that $Y$ has at least two Jordan blocks on \emph{each} end.
Set $P=tI-X$. Consider six unknown $n$-by-$n$ matrices
$p,y,y',z,z',c$ over $K[t]$ and three linear matrix equations
\begin{equation}\label{eq:lin}
 \begin{aligned}
 yP-Py'+[Y,p]&=0,\\
 zP-Pz'+[Z,p]&=0,\\
 [y,Z]+[Y,z]&=Pc .
 \end{aligned}
\end{equation}
These are the first variations of $YP=PY'$, $ZP=PZ'$ and
$[Y,Z]=PC$ at $Y'=Y$, $Z'=Z$, $C=0$.

Let $\mathcal L$ be the space of six-tuples of constant coefficients
of polynomial solutions. Then
\begin{equation}\label{eq:lower}
 \dim_K\mathcal L\ge3n^2 .
\end{equation}
Indeed the linear map defining~\eqref{eq:lin} has domain free of
rank $6n^2$ and target free of rank $3n^2$ over the principal ideal
domain $K[t]$. Its image is free, so the kernel is a direct summand
of rank at least $3n^2$. Reduction modulo $t$ preserves the inclusion
of this summand. We count the full six-tuples throughout, without
assuming independence of their images in a tangent space.

Write uniquely
\[
 p=-x+PH,\qquad y=v+PA,\qquad z=w+PB
\]
with $x,v,w$ constant. This is division with the monic matrix $P$ on
the left, obtained by removing the leading term repeatedly. In the
first equation of~\eqref{eq:lin} the constant remainder is
$[X,v]+[x,Y]$ and the left multiple of $P$ is
$P(v+AP-y'+[Y,H])$. The other equations give in the same way
\begin{equation}\label{eq:split}
 \begin{aligned}
 {[X,v]}+[x,Y]&=[X,w]+[x,Z]=[v,Z]+[Y,w]=0,\\
 y'&=v+AP+[Y,H],\\
 z'&=w+BP+[Z,H],\\
 c&=[A,Z]+[Y,B].
 \end{aligned}
\end{equation}
In particular~\eqref{eq:der} applies to $(x,v,w)$. Also,
by~\eqref{eq:split}, $[Y,Z]=0$ and the Jacobi identity,
\begin{equation}\label{eq:right}
 [y',Z]+[Y,z']=cP .
\end{equation}

The three translations are realized in~\eqref{eq:lin} by
$p=-\alpha I$, $y=y'=\beta I$, $z=z'=\gamma I$, $c=0$.
Subtracting these solutions first costs at most three dimensions.
More precisely, let $\mathcal L_0$ denote the space of constant
coefficients of those solutions for which~\eqref{eq:der} holds with
all three scalars zero. Then
$\dim\mathcal L\le3+\dim\mathcal L_0$.

Write the subscript $0$ for evaluation at $t=0$.
On $\mathcal L_0$ we have
\[
 p_0=-SX+X(S-H_0).
\]
These matrices map $\ker X$ into $XV$, a condition of codimension
$r^2$. The $p_0$ projection contributes at most $n^2-r^2$.
In its kernel, $SX=X(S-H_0)$, so $S$ preserves $XV$ and
$S-H_0$ preserves $\ker X$. Equations~\eqref{eq:lin} give
\[
 y_0X=Xy'_0,\qquad z_0X=Xz'_0.
\]
On $V_+$ the actions of $y_0,z_0$ are induced by
$DY+[S,Y]$ and $DZ+[S,Z]$, respectively, as the left multiples of
$X$ drop out. On $V_-$ the actions of $y'_0,z'_0$ are induced by
$DY+[S-H_0,Y]$ and $DZ+[S-H_0,Z]$, since the right multiples of
$X$ drop out in~\eqref{eq:split}. The end spaces have constant bases
coming from the Jordan form of $X$, so derivation commutes with passage
to these actions. Lemma~\ref{lem:end} bounds the dimension of the
simultaneous projection to both pairs by $2(r^2-2)$.

For a pair $a,b$ with $aX=Xb$, prescribing the induced $a$ on $V_+$
and $b$ on $V_-$ leaves at most $n^2-r^2$ parameters.
In the kernel of these two actions, $a$ maps $V$ into $XV$ and $b$
factors through $V/\ker X$. Its projection to $V/\ker X$ is prescribed
by $a$ via the isomorphism $X:V/\ker X\to XV$. This gives at most
$n(n-r)+r(n-r)=n^2-r^2$ parameters. Apply this to each of the two
pairs. Finally~\eqref{eq:lin} and~\eqref{eq:right} prescribe $Xc_0$
and $c_0X$ once the four entries are fixed. The remaining freedom is at
most $\dim\operatorname{Hom}(V/XV,\ker X)=r^2$.
Successive projections now give
\[
 \dim\mathcal L
 \le 3+3(n^2-r^2)+2(r^2-2)+r^2=3n^2-1,
\]
contradicting~\eqref{eq:lower}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Every simultaneous generalized eigenspace therefore has one end on
which $Y$ is cyclic. On each block $Z$ is a polynomial in $X,Y$.
Lemma~\ref{lem:pair} puts each block in the closure of the simultaneously
diagonalizable triples over $K$, also after restoring the scalar shifts.
This property is preserved under direct sums. Indeed one can test
polynomial vanishing on block sums by taking the closure one block at
a time. It is also preserved under conjugation.

Thus the generic triple belongs to the principal component over $K$.
Every complex polynomial vanishing on simultaneously diagonalizable
triples still vanishes on such triples over $K$, by substitution of a
common change of basis and three diagonal matrices and clearing the
determinant denominator over the infinite field $\C$. The ideal of the
principal component is consequently contained in $\mathfrak p$.
Minimality forces equality.
\end{proof}

\section{A dimension count in all sizes at least 29}\label{sec:large}

\begin{proof}[Proof of Corollary~\ref{cor:large}]
Let $a=\lceil N/4\rceil$, $\delta=4a-N$ and $b=2a-\delta$.
Then $a\ge8$, $0\le\delta\le3$ and $N=2a+b$. Use block sizes
$a,b,a$ and form
\[
 T_i=\lambda_i I+G D_i G^{-1},\qquad
 G=\begin{pmatrix}I&L&M\\0&I&J\\0&0&I\end{pmatrix},
 \qquad
 D_i=\begin{pmatrix}0&0&0\\ A_i&0&0\\ C_i&B_i&0\end{pmatrix}
 \quad (1\le i\le3).
\]
The commutation equations are precisely
$B_iA_j=B_jA_i$ for $i<j$. Impose the open conditions that
$[A_1\ A_2]$ has rank $b$ and $B_1A_1$ is invertible. These are
compatible. Decompose the middle block into summands of dimensions
$a$ and $b-a$. Take $A_1$ to be inclusion into the first summand,
$B_1$ projection onto it, and $A_2$ a surjection onto the second
summand. Take $A_3=B_2=B_3=0$.

There are $6ab$ entries of the $A_i,B_i$ and $3a^2$ scalar equations.
By the height theorem, every component meeting the open conditions
has dimension at least $6ab-3a^2$. The free entries of the $C_i$,
the three upper blocks of $G$, and the scalar shifts contribute
$3a^2$, $2ab+a^2$, and 3 more dimensions, respectively.

All parameters can be recovered rationally. First
$\lambda_i=\tr(T_i)/N$. Write $Q_i=T_i-\lambda_i I$.
The image of $Q_1^2$ is the image under $G$ of the last block since
$B_1A_1$ is invertible. The sum of the images of the $Q_i$ is the
image under $G$ of the last two blocks, by the rank condition on
$[A_1\ A_2]$. The smaller subspace is the graph over the last
block of $(M,J)$. The intersection of the larger one with the first two
blocks is the graph of $L$ over the middle block. Recovering graph
matrices uses only linear algebra on open sets where the chosen minors
are nonzero. Conjugation by $G^{-1}$ now recovers all the $D_i$.

The dimension of the image closure is therefore at least
$8ab+a^2+3$, and
\[
 (8ab+a^2+3)-(N^2+2N)=a(a-8)+4-(\delta-1)^2\ge0.
\]
For example at $N=32$ the two dimensions compared are at least
$1091$ for this family and exactly $1088$ for the principal component.
Even in the equality case $N=29$, the family cannot be contained in
the principal component. Its closure lies in the closed set
$(T_1-\tr(T_1)I/N)^3=0$, which cuts out a proper closed subset of the
irreducible principal component. Hence there is a nonprincipal component,
and Theorem~\ref{thm:main} proves nonreducedness.
\end{proof}

\section{The Hilbert scheme of points in affine three-space}

Write $H_N=\operatorname{Hilb}^N(\mathbb A^3_{\C})$.
Its smoothable component is the closure of the locus of $N$ distinct
points. The following gives the affine three-space case of the
expectation discussed by Jelisiejew, Ramkumar and Sammartano
\cite[p.~1]{JRS}.

\begin{corollary}\label{cor:hilb}
For every $N\ge1$, the smoothable component is the only component
at whose generic point $H_N$ is reduced.
\end{corollary}
\begin{proof}
Let $U$ be the open subscheme of $\mathcal C_N\times\mathbb A^N$
of triples with a chosen cyclic vector $u$, so the vectors
$f(T_1,T_2,T_3)u$ span the underlying space. This is open by the
basis determinant condition. By \cite[Proposition~3.7 and
Section~3.4]{JS}, $U\to H_N$ is a Zariski locally trivial principal
$\GL_N$-bundle. Concretely, a frame of the rank $N$ algebra of a
family of finite subschemes gives the three coordinate multiplication
matrices and the vector representing $1$. Conversely evaluation on
the cyclic vector presents the framed module as a quotient of the
polynomial algebra by an ideal. These constructions work over arbitrary
base schemes.

Thus components of $H_N$ correspond to components of $U$, which in
turn are the nonempty intersections of $U$ with the products of
components of $\mathcal C_N$ and $\mathbb A^N$. Here the first
correspondence follows from local triviality and irreducibility of
$\GL_N$, and the second from openness. Both preserve and reflect
reducedness at the corresponding generic points. Indeed locally we
are taking a product with an open subset of affine space and passing
to a nonempty open on the component. The local ring at the new
generic point is a localization of a polynomial extension of the old
generic local ring. This is a faithfully flat local extension, and it
is a field when the old ring is a field.

The principal component meets the cyclic locus, as is seen with
distinct eigenvalues of $T_1$ and a vector having all coordinates
nonzero in the eigenbasis. Such framed triples describe $N$ distinct
points with distinct first coordinates, a dense open in the locus of
$N$ distinct points. Hence the principal component corresponds exactly
to the smoothable component. Theorem~\ref{thm:main} proves the claim.
\end{proof}

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria and is
responsible for the submission decision. OpenAI's Codex, using GPT
models, developed the arguments, drafted the manuscript, worked on
verification code and carried out internal checks. All proofs are given
in the text. This paper makes no claim of independent human review or
of formal verification of the full component theorem.


\begingroup\small
\begin{thebibliography}{99}

\bibitem{CN}
T.-H.~Chen and B.-C.~Ng\^o,
\emph{On the Hitchin morphism for higher dimensional varieties},
\href{https://math.uchicago.edu/~ngo/Chen-Ngo.pdf}{author's version},
Section~3.

\bibitem{HO}
J.~Holbrook and M.~Omladi\v{c},
\emph{Approximating commuting operators},
Linear Algebra Appl. \textbf{327} (2001), 131--149.

\bibitem{JRS}
J.~Jelisiejew, R.~Ramkumar and A.~Sammartano,
\emph{The Hilbert scheme of points on a threefold: broken Gorenstein
structures and linkage},
\href{https://arxiv.org/abs/2409.17009v2}{arXiv:2409.17009v2} (2026).

\bibitem{JS}
J.~Jelisiejew and K.~\v{S}ivic,
\emph{Components and singularities of Quot schemes and varieties of
commuting matrices},
\href{https://arxiv.org/abs/2106.13137v4}{arXiv:2106.13137v4} (2022).

\bibitem{Lin}
Y.-C.~Lin,
\emph{A solution to the Gerstenhaber problem for three commuting matrices},
\href{https://hexagonmath.org/2611.01040v1}{Hexagon 2611.01040v1}
(2026).

\bibitem{NS}
N.~V.~Ngo and K.~\v{S}ivic,
\emph{On varieties of commuting nilpotent matrices},
Linear Algebra Appl. \textbf{452} (2014), 237--262.
See also \href{https://arxiv.org/abs/1308.4438v2}{arXiv:1308.4438v2}.

\end{thebibliography}
\endgroup
\end{document}